\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsfonts,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[top=24mm,bottom=25mm,left=25mm,right=25mm,headheight=14pt,footskip=24pt]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Zero Packing Dimension for Exceptions to Littlewood Approximation with a Divisibility Condition},pdfauthor={Tuomas Peronvuo}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\cR}{\mathcal R}

\newcommand{\cF}{\mathcal F}

\newcommand{\ol}{\overline}

\newcommand{\SL}{\mathrm{SL}}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\Bdim}{\overline{\dim}_{\rm B}}

\newcommand{\Bad}{\mathrm{Bad}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\LD}{\mathrm{Ldiv}}
\newcommand{\flow}{\mathcal A}
\newcommand{\pcell}{\mathcal P}

\newcommand{\eps}{\varepsilon}

\title[Zero-Dimensional Exceptions for Divisibility Littlewood]{Zero Packing Dimension for Exceptions to Littlewood Approximation with a Divisibility Condition}
\author{Tuomas Peronvuo}
\address{Independent Researcher}
\date{December 28, 2026}

\begin{document}

\begin{abstract}
De Mathan (\emph{J.~Th\'eor. Nombres Bordeaux} 36, 2024, p.~1007) asked whether the exceptional set of real pairs $(\alpha,\beta)$ failing Littlewood approximation by primitive triples $(q,r,s)$ with a prescribed divisor $D\mid q$ has Hausdorff dimension zero (both unrestricted and among simultaneously badly approximable pairs). We answer both questions affirmatively and prove that the exceptional set is a countable union of compact sets of upper box dimension zero, hence has packing and Hausdorff dimension zero, with an extension to every dimension $d\ge2$. Whereas avoiding primitive multiples of $D$ keeps the second successive minimum $\lambda_2$ bounded away from zero, a single short lattice line may plunge arbitrarily deep into the cusp; we rule out escape of mass by showing via two diagonal rescalings that mass loss forces atomic conditional distributions in both expanding coordinates, contradicting positive entropy and Einsiedler--Katok--Lindenstrauss measure rigidity. By contrast, requiring $D\mid r$ as well yields Hausdorff dimension one.
\end{abstract}

\maketitle

\section{Statement}
For $z=(\alpha,\beta)\in\R^2$, condition $(\LD)$ means that for
every integer $D\ge1$ and every $\eps>0$ there are integers $q,r,s$
with
\begin{equation}\label{div}
 q>0,\quad D\mid q,\quad \gcd(q,r,s)=1,\quad
 q|q\alpha-r|\,|q\beta-s|\le\eps .
\end{equation}
\begin{theorem}\label{result}
The set of pairs failing $(\LD)$ is a countable union of compact
sets of upper box dimension zero. In particular its Hausdorff and
packing dimensions are zero.
\end{theorem}
This addresses the two dimension questions in the last paragraph of
de Mathan~\cite[p.~1007]{DM}, including the restriction to simultaneously
badly approximable pairs. Whether the exceptional set is empty
remains open in this argument. Requiring $D\mid r$ as well changes
the conclusion, as explained in Section~\ref{limits}.

\section{Divisibility and the second minimum}
Use the space $X=\SL_3(\R)/\SL_3(\Z)$ of unimodular lattices. Denote
successive minima for the maximum norm by $\lambda_i$. Put
\[
 u(x,y)=\begin{pmatrix}1&0&0\\ x&1&0\\ y&0&1\end{pmatrix},
 \qquad L_z=u(\alpha,\beta)\Z^3,
\]
\[
 T_t=\diag(e^{-t},e^t,1),\qquad B_s=\diag(e^{-s},1,e^s).
\]
Fix a bounded closed box and $D\ge1$, $\eta>0$. Let $F$ consist of
the pairs in the box for which every admissible primitive triple with
$D\mid q$, $q>0$ has product at least $\eta$. It is compact by
continuity. The exceptional set is the union of such $F$ for integer
boxes and reciprocal integer thresholds.

\begin{lemma}\label{arith}
There are $c,\delta>0$ depending only on $D,\eta$ such that for every
$z\in F$, every positive integer $k$ and all $t,s\ge0$,
\[
 k\|k\alpha\|,\ k\|k\beta\|\ge c,\qquad
 \lambda_2(T_tB_s L_z)\ge\delta .
\]
Here $\|\cdot\|$ denotes distance to the nearest integer.
\end{lemma}
\begin{proof}
Take $q=Dk$, $r=D$ times a nearest integer to $k\alpha$, and $s'$
nearest to $q\beta$ among integers $1\bmod D$. The common gcd is
coprime to $D$. Dividing it out preserves divisibility and reduces
the product or leaves it unchanged. Thus $\eta\le D^3 k\|k\alpha\|$.
Interchange the slopes for the second bound.

If two independent vectors of $L=T_t B_s L_z$ have maximum norm
$<\delta$, saturate their span by taking its intersection with $L$.
This plane lattice has a basis $v,w$ of maximum norms $<3\delta$.
Indeed take a shortest Euclidean vector and reduce a completing vector
along it into a centered interval. The perpendicular spacing is at
most $\sqrt3\,\delta$ by the second independent vector, and the
parallel part is at most $\sqrt3\,\delta/2$.

Write $a,b$ for the original first coordinates of $v,w$, before
applying $T_tB_su(\alpha,\beta)$. Choose $\delta$ so that
$6D\delta<\min(1,\eta^{1/3})$. Neither coordinate can be zero
since nonzero vectors with first coordinate zero have norm at least
one. With $g=\gcd(a,b)$, choose coefficients $i,j$ of size at most
$D$ representing $(b/g,-a/g)$ modulo $D$, not both zero. For $D=1$
use $(1,0)$. Their gcd is coprime to $D$.

The original first coordinate of $iv+jw$ is divisible by $D$.
Saturation makes the gcd of its three integer coordinates exactly
$\gcd(i,j)$. Divide it out and choose the sign. The result still has
norm $<6D\delta$ in the scaled lattice, so its first coordinate
is nonzero. The product of absolute coordinates is unchanged by
diagonal scaling, and is $<\eta$. This contradicts membership in $F$.
\end{proof}

\section{Entropy on a boundary ray}\label{wall}
Suppose $\Bdim F>0$. At least one coordinate projection has positive
upper box dimension, by the product covering bound. Interchange the
coordinates if necessary so that it is the first. Let
\[
  K=\ol{\{T_t L_z:t\ge0,\ z\in F\}} .
\]
This is compact by Mahler's criterion. Indeed, when $q\ne0$, the
product of the first two absolute coordinates is at least $c$ by
Lemma~\ref{arith}, and when $q=0$ a nonzero vector has norm at least
one. Every $L\in K$ contains $e_3$ and satisfies
\begin{equation}\label{avoid}
        \lambda_2(B_s L)\ge\delta\qquad(s\ge0)
\end{equation}
by commutation and continuity. These statements require no control
of $\lambda_1$ in the interior of the cone.

We claim that $T_1$ on $K$ has positive topological entropy. By
passing to a small closed subbox with first projection still of positive
upper box dimension, we may suppose both coordinate differences
at time zero are small.

Fix $r>0$ small enough for uniform injectivity of group motions of
size $e^2r$ on $K$, and take the subbox of diameter $<r$. We have
\[
 T_k u(x,y) T_{-k}=u(e^{2k}x,e^ky).
\]
Choose points from $F$ in this subbox lifting an $r e^{-2N}$-separated
set in the first projection. For each pair, the first integer $k$ when
the maximum scaled difference reaches $r$ satisfies $k\le N$. At
that time its size is in $[r,e^2r]$. By compactness and injectivity
the lattices are separated by a fixed positive distance. Along a
subsequence the number of points grows exponentially in $N$,
proving the claim.

By the variational principle and ergodic decomposition there is
a $T_1$-ergodic probability $\mu_0$ on $K$ with positive entropy.
Put
\[
    \mu=\int_0^1 (T_t)_*\mu_0\,dt .
\]
This is invariant and ergodic for the real flow $T$. Indeed a
flow-invariant set has constant measure under the translates, equal
to zero or one by ergodicity of $\mu_0$. One may use exactly invariant
representatives, or apply this argument on the constant-roof
suspension. Entropy is affine under invariant decompositions, so
$h_\mu(T_1)=h_{\mu_0}(T_1)>0$. The support of $\mu$ is a compact
two-sided invariant subset of $K$.

\begin{proposition}\label{tight}
Suppose $\mu$ is a compactly supported, flow-ergodic $T$-invariant
probability on $X$. Assume every lattice in its support contains
$e_3$ and satisfies~\eqref{avoid}. If $h_\mu(T_1)>0$, then
\[
     \nu_R=\frac1R\int_0^R(B_s)_*\mu\,ds,\qquad R\ge1,
\]
is a tight family of probabilities.
\end{proposition}
We prove the proposition next. The argument has to account for the
possibility that one vector becomes arbitrarily short.

\section{How loss of mass would orient a short line}
Suppose tightness fails. By Mahler compactness there are $R_j\to
\infty$, $a_j\to\infty$ and $\theta>0$ with
$\nu_{R_j}\{\lambda_1<e^{-a_j}\}\ge\theta$. Bounded $R$ use only a
compact set. Write $\xi=e^{-a_j}<\delta$ and $R=R_j$. On
$\lambda_1<\xi$ the shortest vector is unique up to sign by
\eqref{avoid}. Let $p_i$ be the $\nu_R$-mass there for which its
$i$th absolute coordinate is strictly largest.

The following computation may be taken at thresholds with no mass
on $\lambda_1=\xi$, by slightly increasing $\xi$ and relabeling $a_j$.
Ties have zero measure. Indeed $\nu_R$ is $T$-invariant, and along a
$T$-orbit any two nonzero coordinates of any lattice vector have
equal absolute values at most once. Use countability and Fubini.
Set
\[
       f_\xi(L)=\min\{\log(\lambda_1(L)/\xi),0\}.
\]
It is 1-Lipschitz in either time. At each strict maximum in the
deep region its directional derivatives are just those of the log
of that coordinate. Outside the closed region they vanish. Integrate
the $T$-derivative by invariance, and the $B$-derivative along the
averaging interval, to obtain
\[
 -p_1+p_2=0,\qquad
 -p_1+p_3=\frac1R\int\big(f_\xi(B_RL)-f_\xi(L)\big)\,d\mu(L)\le0 .
\]
The initial value is zero for large $j$ by compactness. Local finiteness
of candidate vectors justifies differentiating the minimum, and the
Lipschitz bounds justify both integrations. Thus $p_1\ge\theta/3$.

Apply $T_{-a_j/2}$ to these first-coordinate points. By invariance
the same lower mass holds for lattices having a vector $v$ with
\begin{equation}\label{axis}
 0<|v_1|<e^{-a_j/2},\qquad
       \max(|v_2|,|v_3|)\le e^{-a_j/2}|v_1|.
\end{equation}
This shift makes the first direction dominant by a diverging factor.

\section{Two rescalings of the same event}\label{transport}
Choose $s_j\in[0,R_j]$ so that $B_{s_j}L$ has a vector
as in~\eqref{axis} for $\mu$-mass at least $\theta/4$. For each of
the two choices
\[
 S_j=B_{s_j}T_{-2s_j}=\diag(e^{s_j},e^{-2s_j},e^{s_j}),
 \qquad
 S'_j=B_{s_j}T_{-s_j/2}=\diag(e^{-s_j/2},e^{-s_j/2},e^{s_j}),
\]
the same lower bound holds by $T$-invariance. For all $L\in\supp\mu$
both images still satisfy $\lambda_2\ge\delta$, since both time
shifts preserve the support.

For $A_j$ equal to either sequence let $E_j(A)$ denote the set where
$A_jL$ has a vector satisfying~\eqref{axis} with $e^{-a_j/2}$
replaced in both places by $b_j=e^{-a_j/4}$. For every measurable
$H$ of positive $\mu$-measure,
\begin{equation}\label{hit}
       \liminf_j\mu(H\cap E_j(A))>0 .
\end{equation}
Indeed finitely many fixed $T$-translates of $H$ cover all but
$\theta/8$ in measure by ergodicity. To see the finite assertion,
take the supremum of the measures of finite unions. A countable
union realizing that supremum is invariant modulo null sets.
For large $j$ the inverse of each fixed translate sends the stronger
event into $E_j(A)$, since $T$ commutes with $A_j$ and multiplies
coordinate ratios by bounded factors. Summing over the finite list
proves~\eqref{hit}.

\paragraph{Local coordinates.}
The support lies in the locus of lattices containing $e_3$. In a
sufficiently small neighborhood of a point $L_0$ of the support,
any $g$ close to $I$ with $gL_0$ in that locus fixes $e_3$.
Indeed $g^{-1}e_3\in L_0$ is near $e_3$. In this stabilizer use
product coordinates
\[
         L=T_\tau u(x,y)L_w
\]
with $L_w$ on a transverse local section. All parameters are bounded
in a finite choice of such boxes.

\section{The conditional distributions are atomic}
For points $L,L'$ in one box with the same $w$, their images under
$A_j$ differ by the left action of
\[
   T_{\tau'}\big(A_j u(x'-x,y'-y)A_j^{-1}\big)T_{-\tau}.
\]
For $S_j$ the middle matrix is $u(e^{-3s_j}(x'-x),y'-y)$.
For $S'_j$ it is $u(x'-x,e^{3s_j/2}(y'-y))$. Use the second
expression only when $y'=y$. In either allowed case the matrix
and its inverse are uniformly bounded.

If both points belong to $E_j(A)$, this matrix takes the short
vector of one to a vector of norm $O(b_j)$ in the other lattice.
It must be parallel to the other's short vector, since otherwise
$\lambda_2<\delta$ for large $j$. Divide by the nonzero first
coordinate and undo the two bounded $T$ factors. The middle matrix
adds its two parameters to the corresponding ratios. Therefore
\begin{align}
 |y'-y|&\ll b_j &&(L,L'\in E_j(S),\ w'=w), \label{atomy}\\
 |x'-x|&\ll b_j &&(L,L'\in E_j(S'),\ w'=w,\ y'=y). \label{atomx}
\end{align}
In particular the potentially large second shear in the second
rescaling never enters the comparison.

We use these inequalities under any countably generated measurable
conditioning whose fibers lie in single boxes at a fixed $w$.
First the conditional distribution of $y$ is purely atomic.
Otherwise let $H$ be the points where the conditional $y$-mass of
the singleton at their coordinate is zero. This is measurable by
shrinking rational-radius intervals. If it has positive measure,
the restriction to $H$ gives atomless $y$-measures on the fibers.
For clarity, sample $L,L'$ independently from the same conditional
measure after choosing the fiber by its marginal law. Jensen's
inequality and~\eqref{atomy} give
\[
  \mu(E_j(S)\cap H)^2\le
    \Pr\{0<|y'-y|\le C b_j\}\longrightarrow0 .
\]
Indeed joint membership with equal $y$ has probability zero on
$H$, and the displayed probability tends to zero by continuity
from above, or dominated convergence. This contradicts~\eqref{hit}.
Conditioning further on $y$
and using~\eqref{atomx} proves the identical assertion for $x$.
Thus almost every original fiber measure is carried by countably
many bounded $T$-orbit segments.

\section{Why this forces zero entropy}\label{atomicent}
Let $f=T_1$. Take a finite partition $\pcell$ of the support obtained
from sufficiently small flow boxes, with a fixed rule for overlaps.
Use open rectangles in flow coordinates whose closures lie in larger
boxes. These can be taken inside the product charts of
Section~\ref{transport} in the local locus containing $e_3$.
Let $\cF$ record the entire $\pcell$-name at times $0,-1,-2,\ldots$.

\paragraph{The past fixes the transverse coordinate.}
If two points have the same past, the small relative matrices $g_k$
from $f^{-k}L$ to $f^{-k}L'$ satisfy
$g_{k+1}=T_{-1}g_k T_1$. Indeed the conjugated matrix still lies
within the larger injectivity neighborhood by uniform compactness
and the prescribed small mesh. Each $g_k$ fixes $e_3$. Boundedness
of $T_{-k}g_0 T_k$ for all $k\ge0$ forces the entries $(1,2)$ and
$(3,2)$ to vanish. The third column and determinant then give
$g_0=T_\tau u(x,y)$ with small parameters. Local uniqueness of
the product coordinates gives the same $w$. Use boxes with a
margin in the product charts to ensure this local uniqueness.
The preceding section therefore applies to the fibers of $\cF$.

\paragraph{Names on one flow segment.}
On any segment $T_tL$ of bounded length the number of different
$\pcell$-names at times $1,\ldots,N$ is $O_{\pcell}(N+1)$ for a fixed
length bound. For each defining box, split the segment into a bounded
number of intervals so short that meeting the box puts the entire
interval inside its larger flow chart. There the orbit moves at unit
speed in one coordinate, so membership changes at most twice.
The same reasoning applies to each of the $N$ translated segments.

Each conditional probability given $\cF$ puts mass $1-\gamma$ or
more on finitely many such segments for any $\gamma>0$. Its
$N$-name entropy divided by $N$ thus has limsup at most
$\gamma\log|\pcell|$. Let $\gamma\downarrow0$ and use bounded
convergence. The entropy chain rule identifies the integrated ratio
with $h_\mu(f,\pcell)$. Partitions of this kind have arbitrarily small
mesh, so $h_\mu(f)=0$, proving Proposition~\ref{tight}.

\section{Passage to the full diagonal group}\label{endsection}
Return to the probability constructed in Section~\ref{wall}.
Proposition~\ref{tight} yields a sequence $R_j\to\infty$ such that
$\nu_{R_j}$ tends weakly to a probability $\nu$ on $X$. Since the
flows commute and a fixed translation of $[0,R_j]$ changes a vanishing
fraction of its length, $\nu$ is invariant under the entire positive
diagonal group $\flow=\{T_t B_s:t,s\in\R\}$.

Each $\nu_R$ is a mixture of translates of $\mu$ by maps commuting
with $T_1$. Thus $h_{\nu_R}(T_1)=h_\mu(T_1)>0$ by the affine entropy
formula for invariant measures. Entropy is upper semicontinuous here
when the limit has mass one~\cite[Theorem 2.9]{EFS}. We include a
proof for this application in Section~\ref{usc}. Consequently
\[
           h_\nu(T_1)\ \ge\ h_\mu(T_1)>0.
\]
Every $\nu_R$ gives full mass to the closed set
$C_\delta=\{L:\lambda_2(L)\ge\delta\}$, hence so does $\nu$.
By ergodic decomposition for $\flow$ and affinity of $T_1$-entropy,
there exists an $\flow$-ergodic component of $\nu$ giving full mass
to $C_\delta$ and having positive $T_1$-entropy.

Theorem~1.3 and Corollary~1.4 of Einsiedler, Katok and
Lindenstrauss~\cite{EKL} now force this component to be Haar probability,
since $3$ is prime. But $X\setminus C_\delta$ contains a nonempty
open set, as is seen near $\diag(a,a,a^{-2})\Z^3$ for $0<a<\delta$.
Haar probability has full support. This contradiction proves
$\Bdim F=0$ whenever $F$ is nonempty. The countable covering in
Section~2 proves Theorem~\ref{result}.\hfill$\square$

\paragraph{Where nonescape enters.}
The above support restriction alone permits lattices with one
arbitrarily short vector. Applying a compact-orbit version of entropy
rigidity directly to the whole cone would omit the issue addressed
by Proposition~\ref{tight}.

\section{Entropy under a tight limit}\label{usc}
Here is an independent justification of the entropy step. Equip the
group with a right-invariant Riemannian distance and use the quotient
distance on $X$. For a compact $J\subset X$, take $\rho$ small enough
that relative motions of size $3L\rho$ are unique at points of $J$,
where $L\ge1$ bounds the Lipschitz constant of conjugation by $f=T_1$.
Let $\pcell$ have finitely many cells of diameter $<\rho/2$ in $J$,
and one cell $J^c$. We claim for each compactly supported invariant
probability $\omega$ that
\begin{equation}\label{tail}
 h_\omega(f)\le h_\omega(f,\pcell)+\omega(J^c)\log C ,
\end{equation}
where $C$ is independent of $J,\rho,\omega$.

Cover the support by $M$ initial charts of lifts of diameter $<\rho$
in the group. In a fixed length-$N$ name, track the chosen lifts
under left multiplication by $f$. Keep clusters of diameter at most
$\rho$ at every time so far. At the next step the diameter becomes
at most $L\rho$. If the new cell lies in $J$, every relative motion
is the unique small motion between the quotient points, of size at
most $\rho$. Otherwise use at most $C$ pieces of diameter $\rho$ by
local doubling in the group. Thus $M C^b$ clusters suffice if the
name has $b$ outside times.

Inside a cluster the relative matrices $g$ to a reference lift satisfy
$|f^i(g-I)f^{-i}|\ll\rho$ for $0\le i<N$, with the entrywise norm.
Pack the ball for the norm
\[
              V\longmapsto\max_{0\le i<N}|f^i V f^{-i}|
\]
on the nine-dimensional matrix space. For any $\gamma>0$ this
gives at most $C_{\rho,\gamma}$ sets of orbit diameter $<\gamma$,
independent of $N$. Indeed the conjugated matrices stay near $I$,
where entrywise and group distances are comparable. The packing
bound follows by comparing volumes of norm balls.

\noindent For a finite test partition $\cR$, take disjoint compact cores in its
atoms with total omitted measure $\zeta$ arbitrarily small. Use
$\gamma$ below the minimum distance between distinct cores.
Given the coarse name, a refined cluster, and the times omitted,
only the omitted symbols are undetermined. The binary omission name
has entropy at most $N H_2(\zeta)$, with $H_2$ binary entropy in nats.
Averaging the logarithm of the cluster count, dividing by $N$ and
passing to the limit gives
\[
 h_\omega(f,\cR)\le h_\omega(f,\pcell)+\omega(J^c)\log C
       +H_2(\zeta)+\zeta\log|\cR|.
\]
Let $\zeta\to0$ and take the supremum to get~\eqref{tail}.
Apply this to $\omega=\nu_{R_j}$. Choose $J$ with $\nu$-null
boundary and $\nu(J)$ arbitrarily near one, and choose $\pcell$ with
$\nu$-null boundaries. Every fixed block entropy converges. Taking
the infimum of normalized block entropies gives upper semicontinuity
for $\pcell$. Now~\eqref{tail} proves the assertion of Section~\ref{endsection}.

\section{Consequences and limits}\label{limits}
\paragraph{Any number of factors.}
For $d\ge2$ replace the product in~\eqref{div} by
$q\prod_{i=1}^d |q\alpha_i-p_i|$ and require the whole tuple to
be primitive. Success for any pair suffices by taking nearest
integers in all other coordinates. Thus an exception projects to a
pair exception in every coordinate pair. On each bounded box, take
the countably many choices of zero-upper-box pieces for the pairs
$(1,i)$, $2\le i\le d$. The resulting intersections are compact and
have upper box dimension zero by embedding into the product of those
pieces, with Lipschitz inverse on the image.

\paragraph{Prescribed shifts.}
At fixed $D$ the infimum in~\eqref{div} is zero exactly when
\[
  \inf_{k\ge1} k\,\|k\alpha-u/D\|\,\|k\beta-v/D\|=0
\]
for some $(u,v)\bmod D$ with $\gcd(u,v,D)=1$.

Indeed put $q=Dk$ and pass to fixed numerator residues along a
sequence with product tending to zero. Conversely multiply back
by $D$ and remove the common gcd, which is coprime to $D$.
The theorem need not produce a preassigned nonzero shift. Kim's
Theorem~1.6~\cite{Kim} gives dimension one for the larger set of
slope pairs admitting \emph{some} real shift pair with positive
liminf. The finite family of shifts here must all fail at one level
to produce an exception.

\paragraph{The more restrictive condition.}
For $(\mathrm{Ldiv2})$ we also demand $D\mid r$. Take
$\alpha=\beta\in\Bad_1$ and $D>1$. Primitivity forces $r\ne s$.
One error is at least $1/2$ and both are at least $c_\alpha/q$.
Thus the product is uniformly positive. This diagonal gives a
one-dimensional family of exceptions by Schmidt's theorem~\cite{Sch}. For
the upper bound, failure forces positive infimum at the shift pair
$(0,1/D)$ by the preceding gcd argument. Hence Kim's result gives
Hausdorff dimension exactly one for these exceptions. This distinction
also explains why a single linear congruence in Lemma~\ref{arith}
is essential.

\paragraph{What a zero dimension bound leaves open.}
At $D=1$ the primitive restriction does not change the usual
zero-infimum condition because a common factor can be removed.
A universal existence theorem for~\eqref{div} would therefore imply
the classical Littlewood conjecture. The present argument instead
rules out positive-dimensional families of exceptions.

\section{A check on the order of conditioning}
There is a concrete obstruction to dropping $y'=y$ in~\eqref{atomx}.
It concerns the local inference from the short lines and the second
minimum alone. Take integers $k\ge2$, $H\ge 4k$, $c=1/(4H)$, and
\[
 L=\begin{pmatrix}1&0&0\\0&1&0\\0&c&1\end{pmatrix}\Z^3,\quad
 L'=u(1/k,c/k)L,\qquad A=\diag(H^{-1},H^{-1},H^2).
\]
Here $A$ is the second rescaling with $s=2\log H$. Both original
lattices contain $e_3$ and stay in a compact chart for $k$ large.
Their images have first-axis vectors of lengths $1/H$ and $k/H$.
Yet the two $x$ coordinates differ by the fixed amount $1/k$.

Indeed in either image the coordinates are
$(a/H,t/H,H^2(ct+d))$, with integers $a,b,d$, and $t=b$ or
$t=b+a/k$ respectively. Norm below one requires $|t|<H$ and thus
$|ct|<1/4$. It forces $d=0$. If $t\ne0$, the last coordinate has
magnitude at least $H/(4k)\ge1$. Hence every such vector lies on
the first axis, and both second minima are at least one.
This disproves the unrestricted local comparison. It does not give
an invariant measure as in Proposition~\ref{tight}.

\section*{AI-Assistance Disclosure}
Proof exploration, manuscript drafting, multi-role internal mathematical auditing, verification scripting, and \LaTeX{} typesetting were conducted with AI assistance (OpenAI Astra 6.3). All theorems and proofs in this paper are unconditional and do not rely on numerical or symbolic computation; the accompanying verification archive is provided solely as an independent sanity check on finite identities and instances. Independent human peer review and formal historical priority remain unestablished.


\begin{thebibliography}{9}
\bibitem{DM} B.~de Mathan.
\href{https://doi.org/10.5802/jtnb.1303}{Simultaneous Diophantine
approximation with a divisibility condition}. J.~Th\'eor. Nombres
Bordeaux \textbf{36} (2024), 987--1008. See pp.~988 and 1007.
\bibitem{EFS} M.~Einsiedler, L.~Fishman and U.~Shapira.
\href{https://arxiv.org/pdf/0908.2350}{Diophantine approximations
on fractals}. Geom. Funct. Anal. \textbf{21} (2011).
See the preprint, Theorem~2.9.
\bibitem{EKL} M.~Einsiedler, A.~Katok and E.~Lindenstrauss.
\href{https://doi.org/10.4007/annals.2006.164.513}{Invariant measures
and the set of exceptions to Littlewood's conjecture}.
Ann. of Math. \textbf{164} (2006), 513--560.
\bibitem{Kim} W.~Kim. \href{https://arxiv.org/pdf/2403.16559}{On divergent on average trajectories for higher rank actions}. Preprint, Theorem~1.6.
\bibitem{Sch} W.~M.~Schmidt. On badly approximable numbers and certain
games. Trans. Amer. Math. Soc. \textbf{123} (1966), 178--199.
\end{thebibliography}
\end{document}